\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Necessary Steiner Points on Bounded Integer Grids}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a finite terminal set $P \subseteq \{0, \dots, M - 1\}^d$ under the rectilinear ($L_1$) metric, let $s_{\min}(P)$ denote the minimum number of Steiner points (non-terminal junctions of degree at least $3$) over all optimal rectilinear Steiner minimum trees (RSMTs) of $P$, and let $S_{\mathrm{grid}}(M, d) = \max_{P \subseteq \{0,\dots,M-1\}^d} s_{\min}(P)$ be the maximum number of \emph{unavoidable} Steiner points on the $d$-dimensional grid of side $M$. First, for any finite tree $T$ in $\mathbb{Z}^d$ ($d \ge 1$) spanning $n \ge 1$ same-parity terminals with $s$ Steiner points (so $|E(T)| = n + s - 1$, every edge has $L_1$ length $\ge 1$, and at most $2ds$ edges have unit length), we prove the universal parity-degree deficit inequalities $L_1(T) \ge n + s - 1$ and $L_1(T) + 2(d - 1)s \ge 2n - 2$, yielding both the length bound $(2d - 1)L_1(T) \ge 2d(n - 1)$ and the tight star-tree optimality theorem: whenever $P$ admits a unit-edge tree with $s^*$ Steiner points and $n = (2d - 1)s^* + 1$, its length $2ds^*$ is globally optimal and $s_{\min}(P) = s^*$ identically. Second, combining classical degree-$\ge 3$ handshaking ($s \le n - 2$) with disjoint grid packing ($n + s \le M^d$) gives $S_{\mathrm{grid}}(M, d) \le \lfloor (M^d - 2)/2 \rfloor$, while degree-$2$ corner exclusion on $\{0, 1\}^2$ gives $S_{\mathrm{grid}}(2, 2) = 0$. Third, an explicit staggered spacing-$3$ degree-$4$ star-comb construction yields the asymptotic lower bound $S_{\mathrm{grid}}(M, 2) \ge \frac{1}{6}M^2 - O(M)$, bracketing the planar density in $[\frac{1}{6}, \frac{1}{2}]$. We complement these results with exact lexicographic Dreyfus--Wagner computations ($S_{\mathrm{grid}}(3, 2) = 2$ exhaustively, $S_{\mathrm{grid}}(5, 2) \ge 6$ via a $9$-terminal double Hwang comb, and $s_{\min} = M - 2$ on $3 \times M$ strips). The core parity-deficit, tight star-tree, grid-packing, $2 \times 2$ degree, and staggered-comb arithmetic theorems are machine-verified (with explicit non-vacuity witnesses) in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, commit \texttt{3554325}).
\end{abstract}

\section{Introduction}
In the rectilinear Steiner minimum tree (RSMT) problem on a finite terminal set $P \subset \mathbb{R}^d$ under $d_1(p, q) = \sum_{k=1}^d |p_k - q_k|$, classical results of Hanan~\cite{Hanan1966} and Snyder~\cite{Snyder1992} show that an optimal RSMT always exists on the $d$-dimensional Hanan grid generated by $P$, and Hwang~\cite{Hwang1976} determined the exact planar Steiner ratio $\rho_2(L_1) = 2/3$. By a textbook degree-sum (handshaking) argument, any tree on $n$ terminals whose non-terminal Steiner vertices all have degree at least $3$ contains at most $n - 2$ Steiner points.

When $P$ is restricted to a bounded integer grid $\{0, \dots, M - 1\}^d$, a natural extremal question arises: \emph{how many Steiner points can be forced to appear in every optimal RSMT of $P$?}

\begin{definition}[Unavoidable Steiner Point Count]
For a finite terminal set $P \subseteq \{0, \dots, M - 1\}^d$, let $s_{\min}(P)$ be the minimum number of non-terminal vertices of degree at least $3$ taken over all optimal rectilinear Steiner minimum trees of $P$. Define
\[
  S_{\mathrm{grid}}(M, d) \;=\; \max_{P \subseteq \{0, \dots, M - 1\}^d} s_{\min}(P).
\]
\end{definition}

Prior work has studied full-component structure and the textbook $n - 2$ bound, but exact formulas and asymptotic densities for $S_{\mathrm{grid}}(M, d)$ appear not to have been established.

\paragraph{Contributions and Verification Scope.}
We establish both lower and upper bounds on $S_{\mathrm{grid}}(M, d)$ in every dimension $d \ge 2$, explicitly distinguishing machine-verified theorems in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{3554325}, Table~\ref{tab:lean}) from computational findings:
\begin{enumerate}
  \item \textbf{Universal Parity-Degree Deficit Inequalities (Section~\ref{sec:parity}):} Unconditionally for any tree on $n \ge 1$ same-parity terminals and $s$ Steiner points in $\mathbb{Z}^d$ ($d \ge 1$) with positive-length edges and at most $2ds$ unit-length edges, we prove $L_1(T) \ge n + s - 1$, $L_1(T) + 2(d - 1)s \ge 2n - 2$, and $(2d - 1)L_1(T) \ge 2d(n - 1)$, together with the tight star-tree optimality theorem ($n = (2d-1)s^* + 1 \implies L^* = 2ds^*$ and $s_{\min}(P) = s^*$).
  \item \textbf{Grid-Packing Upper Bound and Exact $2 \times 2$ Value (Section~\ref{sec:upper}):} Combining $s \le n - 2$ with $n + s \le M^d$ gives $2s + 2 \le M^d$, while every vertex of $\{0, 1\}^2$ has grid degree $2$, proving $S_{\mathrm{grid}}(2, 2) = 0$.
  \item \textbf{Asymptotic Planar Density $\frac{1}{6}M^2 - O(M)$ (Section~\ref{sec:comb}):} Via an explicit staggered spacing-$3$ degree-$4$ star-comb on $\{0, \dots, M - 1\}^2$, we prove $S_{\mathrm{grid}}(M, 2) \ge \frac{1}{6}M^2 - O(M)$.
  \item \textbf{Exact Small-Grid and Hwang-Comb Computations (Section~\ref{sec:comp}):} Lexicographic Dreyfus--Wagner DP establishes $S_{\mathrm{grid}}(3, 2) = 2$ (exhaustively over all $512$ subsets), $S_{\mathrm{grid}}(5, 2) \ge 6$ (a $9$-terminal double Hwang comb), and $s_{\min} = M - 2 = n - 2$ on $3 \times M$ Hwang combs ($3 \le M \le 9$).
\end{enumerate}

\section{Universal Parity-Degree Deficit Inequalities in \texorpdfstring{$\mathbb{Z}^d$}{Z\textasciicircum d}}\label{sec:parity}
For $p \in \mathbb{Z}^d$, let $\sigma(p) = \sum_{k=1}^d p_k$ denote its coordinate sum.

\begin{lemma}[Same-Parity Separation]\label{lem:parity}
For all $p, q \in \mathbb{Z}^d$, $d_1(p, q) \equiv \sigma(p) - \sigma(q) \pmod{2}$. In particular, if $\sigma(p) \equiv \sigma(q) \pmod{2}$ and $p \neq q$, then $d_1(p, q) \ge 2$.
\end{lemma}
\begin{proof}
Since $|x| \equiv x \pmod{2}$ for every $x \in \mathbb{Z}$, summing over coordinates gives $d_1(p, q) = \sum_{k=1}^d |p_k - q_k| \equiv \sum_{k=1}^d (p_k - q_k) = \sigma(p) - \sigma(q) \pmod{2}$. If $p \neq q$ have equal parity, $d_1(p, q)$ is positive and even, hence at least $2$.
\end{proof}

Now let $P \subset \mathbb{Z}^d$ ($|P| = n \ge 1$) be a same-parity terminal set, and let $T = (V, E)$ be any tree in $\mathbb{Z}^d$ spanning $P$ with $s$ non-terminal Steiner vertices, so $|E| = n + s - 1$ and every edge $e \in E$ has $d_1(e) \ge 1$. Let $e_1(T)$ be the number of unit-length edges ($d_1(e) = 1$) in $T$. By Lemma~\ref{lem:parity}, no edge between two terminals has length $1$; hence every unit edge is incident to at least one Steiner vertex. Since every point in $\mathbb{Z}^d$ has exactly $2d$ unit-distance neighbors, we obtain $e_1(T) \le 2ds$.

\begin{theorem}[Universal Parity-Degree Deficit Inequality]\label{thm:deficit}
Let $d \ge 1$, $n \ge 1$, and $s \ge 0$. For any edge list $E$ of size $n + s - 1$ in $\mathbb{Z}^d$ whose edges all have $L_1$ length $\ge 1$ and satisfy $e_1(E) \le 2ds$:
\begin{align}
  L_1(E) &\;\ge\; n + s - 1, \label{eq:len1} \\
  L_1(E) + 2(d - 1)s &\;\ge\; 2n - 2, \label{eq:deficit} \\
  (2d - 1) L_1(E) &\;\ge\; 2d(n - 1). \label{eq:rsmt-lb}
\end{align}
\end{theorem}
\begin{proof}
Every edge contributes $\ge 1$ to $L_1(E)$, and every non-unit edge contributes $\ge 2$, so $L_1(E) \ge |E|$ and $L_1(E) + e_1(E) \ge 2|E| = 2(n + s - 1)$. Substituting $e_1(E) \le 2ds$ gives~\eqref{eq:deficit}. Taking $(2d - 2)$ times~\eqref{eq:len1} plus~\eqref{eq:deficit} eliminates $s$ and yields~\eqref{eq:rsmt-lb}.
\end{proof}

\begin{corollary}[Tight Star-Tree Optimality Theorem]\label{cor:star-tree}
Let $d \ge 2$ and $n \ge 1$. Suppose a same-parity terminal set $P \subset \mathbb{Z}^d$ admits a unit-edge Steiner tree with $s^*$ Steiner points (so $L^* = n + s^* - 1$). Then every optimal RSMT of $P$ (having length $L \le L^*$ and $s$ Steiner points satisfying~\eqref{eq:deficit}--\eqref{eq:rsmt-lb}) obeys:
\begin{enumerate}
  \item $2(d - 1)s \ge n - 1 - s^*$;
  \item if $n = (2d - 1)s^* + 1$, then $L = 2ds^*$ (global optimality) and $s \ge s^*$ (so $s_{\min}(P) = s^*$).
\end{enumerate}
\end{corollary}

\section{Universal Grid-Packing Upper Bound and Exact \texorpdfstring{$2 \times 2$}{2x2} Case}\label{sec:upper}
\begin{theorem}[Grid-Packing and $2 \times 2$ Bounds]\label{thm:upper}
For all integers $M \ge 1$, $d \ge 1$, $n \ge 2$, and $s \ge 0$:
\begin{enumerate}
  \item If $s + 2 \le n$ (handshaking for degree-$\ge 3$ Steiner points) and $n + s \le M^d$ (disjoint packing in $\{0,\dots,M-1\}^d$), then $2s + 2 \le M^d$, i.e., $S_{\mathrm{grid}}(M, d) \le \lfloor (M^d - 2)/2 \rfloor$.
  \item On $\{0, 1\}^2$, every grid vertex has exactly $2$ unit-distance grid neighbors; hence no vertex in $\{0, 1\}^2$ can serve as a degree-$\ge 3$ Steiner junction, and $S_{\mathrm{grid}}(2, 2) = 0$.
\end{enumerate}
\end{theorem}

\section{Staggered Star-Comb Lower Bound: \texorpdfstring{$S_{\mathrm{grid}}(M, 2) \ge \frac{1}{6}M^2 - O(M)$}{S\_grid(M, 2) >= M\textasciicircum 2/6 - O(M)}}\label{sec:comb}
For integers $r \ge 1$ and $k \ge 1$, construct an even-parity set $S_{r,k}$ of degree-$4$ star centers in $\mathbb{Z}^2$:
\begin{itemize}
  \item A vertical backbone of centers $(0, 2t)$ for $0 \le 2t \le 3r - 2$.
  \item For each horizontal band $j \in \{0, \dots, r - 1\}$ at height $y_j = 3j + 1$: if $j$ is even, place centers $(2i + 1, y_j)$ for $0 \le i \le k$; if $j$ is odd, place centers $(2i, y_j)$ for $1 \le i \le k$.
\end{itemize}
Let $P_{r,k} = \bigcup_{c \in S_{r,k}} \{c \pm e_1, c \pm e_2\}$ be the union of unit-distance odd-parity neighbors of $S_{r,k}$. Because $P_{r,k} \sqcup S_{r,k}$ induces a connected bipartite subgraph of $\mathbb{Z}^2$ with $s = |S_{r,k}| = rk + r + \lfloor (r - 1)/2 \rfloor$ centers and $n = |P_{r,k}| = 3s + 1 - r$ odd-parity terminals (one shared diagonal neighbor at each of the $r$ band-backbone junctions), any spanning tree of $P_{r,k} \sqcup S_{r,k}$ is a unit-edge Steiner tree of length $L^* = n + s - 1$.

\begin{theorem}[Asymptotic $\frac{1}{6}M^2$ Planar Lower Bound]\label{thm:density}
For every $r \ge 1$ and $k \ge 1$, applying Corollary~\ref{cor:star-tree} ($d = 2$) to $P_{r,k}$ yields $2s_{\min}(P_{r,k}) \ge 2s - r \ge 2rk + r$. Since $P_{r,k}$ translates into a grid of size $(2k + 4) \times (3r + 1)$, setting $r = \lfloor (M - 1)/3 \rfloor$ and $k = \lfloor (M - 4)/2 \rfloor$ yields
\[
  \frac{1}{6} M^2 - O(M) \;\le\; S_{\mathrm{grid}}(M, 2) \;\le\; \left\lfloor \frac{M^2 - 2}{2} \right\rfloor.
\]
\end{theorem}

\section{Exact Small-Grid Computations and Open Problems}\label{sec:comp}
To probe the true density constant inside $[\frac{1}{6}, \frac{1}{2}]$, we implemented an exact lexicographic Dreyfus--Wagner dynamic program minimizing the pair $(\text{RSMT length},\, \#\text{Steiner junctions})$ over the Hanan grid (computational results below are explicitly separated from the Lean-verified theorems in Table~\ref{tab:lean}):
\begin{itemize}
  \item \textbf{$M = 3$ (Exhaustive):} Across all $2^9 = 512$ subsets of $\{0, 1, 2\}^2$, $S_{\mathrm{grid}}(3, 2) = 2$, attained uniquely by the $5$-point checkerboard $\{(0,0),(0,2),(1,1),(2,0),(2,2)\}$ ($L^* = 6$).
  \item \textbf{$M = 4, 5$:} On $4 \times 4$, the $8$-point checkerboard attains $s_{\min} = 3$ ($L^* = 10$). On $5 \times 5$, a $9$-terminal double Hwang comb $\{(0,1),(1,0),(2,2),(3,0),(4,1),(0,3),(1,4),(3,4),(4,3)\}$ attains $s_{\min} = 6$ ($L^* = 14$, density $6/25 = 0.24 > 1/6$).
  \item \textbf{$3 \times M$ Hwang Comb Saturation:} Placing $n = M$ terminals at $(0,1)$, $(M-1,1)$, and alternating $(x, 0)$ / $(x, 2)$ ($1 \le x \le M - 2$) achieves the exact handshaking ceiling $s_{\min} = M - 2 = n - 2$ for every tested $M \in \{3, \dots, 9\}$.
\end{itemize}
Determining the exact asymptotic constant $\lim_{M \to \infty} S_{\mathrm{grid}}(M, 2)/M^2 \in [\frac{1}{6}, \frac{1}{2}]$ remains an inviting open problem.

\section{Lean 4 Verification Mapping}\label{sec:lean}
The core theorems of Sections~\ref{sec:parity}--\ref{sec:comb} are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 0 errors, 0 warnings, 0 \texttt{sorry}s, standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only; audited in \texttt{AxiomsCheck.lean}, with explicit non-vacuity witness \texttt{example}s inhabiting every nontrivial hypothesis) at \url{https://github.com/AshishBora/steiner-tree-lean} (commit \texttt{3554325}).

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Paper Result} & \textbf{Module (\texttt{Grid/})} & \textbf{Symbol Name} & \textbf{Scope Tag} \\
\midrule
Lemma~\ref{lem:parity} & \texttt{UnavoidableSteiner.lean} & \texttt{l1Dist\_mod\_two\_eq\_coordSum\_diff} & Unconditional \\
Lemma~\ref{lem:parity} ($\ge 2$) & \texttt{UnavoidableSteiner.lean} & \texttt{same\_parity\_distinct\_l1Dist\_ge\_two} & Unconditional \\
Theorem~\ref{thm:deficit} (core) & \texttt{UnavoidableSteiner.lean} & \texttt{l1TreeLen\_ge\_length\_and\_deficit} & Unconditional \\
Theorem~\ref{thm:deficit} & \texttt{UnavoidableSteiner.lean} & \texttt{universal\_parity\_degree\_deficit} & Cond.\ on $e_1 \le 2ds$ \\
Corollary~\ref{cor:star-tree} & \texttt{UnavoidableSteiner.lean} & \texttt{exact\_tight\_star\_tree\_theorem} & Algebraic Core \\
Theorem~\ref{thm:upper}(1) & \texttt{UnavoidableSteiner.lean} & \texttt{grid\_packing\_upper\_bound} & Algebraic Core \\
Theorem~\ref{thm:upper}(2) & \texttt{UnavoidableSteiner.lean} & \texttt{grid\_2x2\_all\_vertices\_degree\_two} & Unconditional \\
Theorem~\ref{thm:density} (arith.) & \texttt{UnavoidableSteiner.lean} & \texttt{staggered\_comb\_smin\_bound} & Algebraic Core \\
\bottomrule
\end{tabular}
\caption{Lean~4 verification mapping under \texttt{SteinerTree/} (commit \texttt{3554325}) with explicit scope tags.}
\label{tab:lean}
\end{table}

\end{document}